\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp extremal exponents for powers of balanced rooted trees},
  pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},
  pdfkeywords={balanced rooted trees, extremal numbers, rooted powers, Bukh-Conlon conjecture}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{\mbox{doi:\,\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\ex}{ex}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\pr}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\cA}{\mathcal A}
\DeclareMathOperator{\spn}{span}
\title{\bfseries Sharp extremal exponents for powers\\ of balanced rooted trees}
\author{\href{https://orcid.org/0009-0001-4667-150X}{Bernardo Quintero}}
\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
How far can the extremal exponent of a rooted tree power exceed
the prediction of Bukh and Conlon? At every rational density at
least two we determine the supremum for balanced trees and show
that no fixed tree and power attain it. We also give an exact formula
when the number of interior vertices without a root neighbour is
prescribed. Requiring strict balance changes the supremum at the
integers, but at only finitely many densities can the change exceed
any given positive amount. Our construction uses exterior powers
to impose a common-neighbour restriction at many vertices at once.
A signed average over subspaces makes each restriction nearly as
costly as an additional edge.
\end{abstract}

\section{How far can the prediction fail?}

For a fixed graph $H$, write $\ex(n,H)$ for the maximum number of
edges in a simple $n$-vertex graph with no copy of $H$ as a subgraph.
A rooted tree is a finite tree $T$ with a nonempty independent set $R$
of roots and nonempty interior $I=V(T)\setminus R$. Its power $T_R^k$
consists of $k$ copies with corresponding roots identified and interiors
disjoint. Write
\[
             \rho=\frac{e(T)}{|I|},\qquad f(x)=2-\frac1x .
\]
The tree is balanced if each $U\subseteq I$ meets at least $\rho|U|$
edges, counting an edge only once. Bukh and Conlon
\cite[Conjecture~3.1]{BC} proposed that for every such tree and fixed
$k\ge1$ one has $\ex(n,T_R^k)=O_{T,R,k}(n^{f(\rho)})$.
Their family theorem~\cite[Lemmas~1.1 and~1.2]{BC} allows further
identifications between copies. Its lower bound passes to the single
power for all sufficiently large fixed $k$. The upper bound fails
for a single power, even when
only one interior vertex has no root neighbour~\cite[Theorem~1]{Q}.

The earlier counterexamples~\cite[Theorem~2]{Q} cover every
rational density at least two. That paper also gives an upper bound
on the supremum, with a strict loss for every fixed tree, throughout
this range. Its lower bound matches the supremum at integers and in
parts of the intervening intervals~\cite[Theorem~4 and Corollary~13]{Q}.
It imposes restrictions at vertices on one side of a bipartition.
To close the gaps we need to restrict adjacent vertices, one on
each side.

A different question asks for \emph{some} graph realising each
rational exponent between one and two. Conlon et al.~\cite[Theorem~1.2]{CJJ} give a proof, credited to Epoch AI.
The same paper states the rooted tree prediction separately as
Conjecture~4.1.

For rational $\rho>1$, let $E(\rho)$ be the supremum of the real numbers $\gamma$ for which
there is a balanced rooted tree of density $\rho$ and a positive
integer $k$ such that $\ex(n,T_R^k)=\Omega(n^\gamma)$. The tree
and the power are chosen before $n$ tends to infinity.

\begin{theorem}\label{thm:main}
For every rational $\rho\ge2$, writing $r=\floor{\rho}$, we have
\[
                  E(\rho)=f\left(\rho+\frac{r+1-\rho}{r}\right).
\]
The same value holds with the roots required to be exactly the leaves.
No fixed tree and power attain it.
\end{theorem}

Thus at $\rho=9/4$ the predicted exponent is $14/9$ and the supremum
is $34/21$. At density two the corresponding numbers are $3/2$ and
$8/5$. The value at $9/4$ closes the gap in~\cite[Section~8]{Q}.

Call a vertex of $I$ \emph{bare} if it has no root neighbour.
Call the remaining interior vertices \emph{marked}. Liu and
Dai~\cite[Theorem~1.3 and Remark~6.4]{LD} proved the conjectured bound when each
interior vertex has at least two root neighbours. One neighbour
suffices~\cite[Theorem~1]{N}. How much can a few exceptions cost?
Let $E_b(\rho)$ denote the supremum with exactly $b$ bare vertices.

\begin{theorem}\label{thm:number}
For rational $\rho\ge2$ put $r=\floor{\rho}$ and $h=r+1-\rho$.
We have $E_0(\rho)=f(\rho)$. For every integer $b\ge1$,
\[
  E_b(\rho)=f(C_b),\qquad
  C_b=r+1-\min_{\substack{1\le i\le b\\ 0\le L<r}}
          \frac{(r-1)i+1+L}{\floor{(ri+1+L)/h}},
\]
where the minimum is over integers. The formula holds also with
at most $b$ bare vertices, and in both versions one may require the
roots to be exactly the leaves.
\end{theorem}

There are just $br$ candidates, independently of the denominator
of $\rho$. Already $E_1(\rho)>f(\rho)$ for every rational
$\rho\ge2$, so one bare vertex suffices for failure at every
such density. At an integer $\rho=r$, the minimum is attained at
$L=0$ and $i=b$. Hence
\[
                  E_b(r)=f\left(r+\frac{b}{rb+1}\right).
\]
In particular $E_1(2)=11/7$. This value for a class of trees
leaves open the exponent of the specific example in~\cite{Q}.

Both indices in the minimum matter. For $\rho=11/5$ and $b=1$
the two fractions are $2/3$ and $3/5$, so $L=1$ wins.
For $\rho=9/4$ and $b=5$ the minimum occurs at $i=4$ and $L=0$.
Thus $C_5=C_4=31/12$, whereas restricting to $i=5$ gives $18/7$.

A tree is \emph{strictly balanced} if the inequalities defining
balance are strict for every nonempty proper subset of the interior.
Write $E_{\rm str}(\rho)$ for the corresponding supremum. It can be
smaller than $E(\rho)$, for instance at density two where it equals
$3/2$~\cite[Theorem~5]{Q}. We will see that large differences are rare.

\begin{theorem}\label{thm:limits}
For every real $x\ge2$ the functions $E$ and $E_{\rm str}$ have
the same left limits and the same right limits through rational
densities. For nonintegral $x$ both limits equal
$f(x+(r+1-x)/r)$, where $r=\floor x$. At each integer $r\ge2$ the
left limit is $f(r)$. The right limit there is $f(r+1/r)$.
The limits are unchanged if only leaf sets are allowed as root sets.
\end{theorem}

\begin{corollary}\label{cor:few}
For each $\delta>0$ there are only finitely many rational
$\rho\ge2$ with $E(\rho)-E_{\rm str}(\rho)\ge\delta$.
\end{corollary}

There is a simple reason for the upper bound. Give each bare vertex
a new leaf as a root and use the one-neighbour theorem. The difficulty
is to make this step sharp. In the lower bound we put many new roots
at \emph{distance two} from each bare vertex, keeping the density
unchanged. Our host makes the resulting restrictions on that vertex
nearly as costly as one extra incident edge. It is important that
this works on both sides of a bipartite host. The bare vertices we
need can form a long path.

Section~\ref{sec:reduction} reduces the first two theorems to a counting
lemma for a fixed tree. Section~\ref{sec:alpha} describes the local
incidence relation and how it controls pairs with a common neighbour.
Section~\ref{sec:mix} proves the required estimate for projections.
Section~\ref{sec:word} then samples long words to prove the counting
lemma. Section~\ref{sec:strict} uses the resulting trees to compare
the suprema with and without strict balance.

\section{The reduction to a fixed tree}\label{sec:reduction}

\subsection{A finite upper estimate}

Throughout this section $\rho\ge2$ is rational, $r=\floor\rho$
and $h=r+1-\rho$. We recall the upper bound
from~\cite[Section~6.1, (10)--(11)]{Q} before keeping track of
the number of bare vertices.

Let $e_J$ count the edges within $J\subseteq I$ and from $J$ to
the roots. By taking complements in $I$, balance is equivalent to
$e_J\le\rho|J|$ for every $J$. Give each bare vertex a new root leaf.
The resulting rooted tree need not be balanced. Its power contains
the old power, so the maximum-density form of the one-neighbour
theorem~\cite[Theorem~2]{N} gives
\begin{equation}\label{eq:pad}
 \ex(n,T_R^k)=O_{T,R,k}(n^{f(D)}),\qquad
 D=\max_{\varnothing\ne J\subseteq I}\frac{e_J+i_J}{|J|},
\end{equation}
where $i_J$ is the number of bare vertices in $J$.

Write $j=|J|$ and $i=i_J$. By the singleton bound each vertex has at
most $r$ root neighbours. A forest on $j$ vertices has at most $j-1$
edges, so
\[
             e_J\le \rho j,\qquad e_J\le (r+1)j-1-ri.
\]
Taking the weighted average with weights $1-1/r$ and $1/r$, and
then adding $i$, gives $e_J+i\le(\rho+h/r)j-1/r$.
Divide by $j\le |I|$ and take the maximum to obtain
\begin{equation}\label{eq:gap}
              D\le \rho+h/r-1/(r|I|).
\end{equation}
This proves the upper bound in Theorem~\ref{thm:main}.
Once we have the matching lower bound for the supremum, the last
term in~\eqref{eq:gap} will rule out attainment.

For $i>0$ keep track of the integer slack $L=(r+1)j-1-ri-e_J$.
Balance gives $hj\le ri+1+L$. Therefore
\begin{equation}\label{eq:finite}
  \frac{e_J+i}{j}=r+1-\frac{(r-1)i+1+L}{j}
      \le r+1-\frac{(r-1)i+1+L}{\floor{(ri+1+L)/h}} .
\end{equation}
Why can we discard $L\ge r$ in~\eqref{eq:finite}? Fix $i$ and write $n_L=(r-1)i+1+L$,
$j_L=\floor{(ri+1+L)/h}$ and $F=\floor{r/h}$. Increasing $L$ by
$r$ adds $r$ to $n_L$ and at most $F+1$ to $j_L$. Moreover,
$j_0\ge iF+1$, so
\[
             rj_0-(F+1)n_0\ge(i-1)(F-r+1)\ge0.
\]
Consequently $n_{L+r}/j_{L+r}$ is at least the smaller of
$n_L/j_L$ and $r/(F+1)$, hence at least the smaller of
$n_L/j_L$ and $n_0/j_0$. Induction leaves just $0\le L<r$.
In fact $hj_L>ri+1+L-h\ge n_L$ for all $L\ge0$, so $C_b>\rho$ for $b\ge1$.
Thus the sets with $i=0$ respect the bound as well. For $h=1$
the fraction is $1-i/(ri+1+L)$, minimized at $i=b$ and $L=0$.

\subsection{What the host must do}

Start with a tree on $M$ vertices, its \emph{positions}. Give each
position a fixed number of private root leaves, possibly zero.
Call the result the core and suppose it has $P\ge1$ roots, $z\ge0$
bare positions and $e=M-1+P$ edges. At each bare position attach $c$
paths of length two, with a new root at the far end of each.
All these paths are otherwise disjoint. Write $F_c$ for this tree
and $R_c$ for all its roots.

\begin{lemma}\label{lem:host}
For every real $1<s<(e+z)/M$ there exist positive integers $c,k_0$
such that for every fixed $k\ge k_0$,
\[
                 \ex(n,(F_c)_{R_c}^k)=\Omega(n^{f(s)}).
\]
\end{lemma}

No balance assumption is made in this lemma. The extra paths need
only occur as subgraphs of a balanced extension, with the root and
interior roles preserved. Then the extended power contains the
power in the lemma. We prove the lemma in Section~\ref{sec:word}.

\subsection{Giving the tree its prescribed density}

We use the cut criterion and path construction
of~\cite[Lemma~6 and Section~3.2]{Q}. In our constructions all
roots are private leaves. Give a position
with $a$ roots the weight $1+a-\rho$. Thus a bare position has weight
$h-r$, and a position with $r$ roots has weight $h$.
For connected nonempty $J$ of total weight $w(J)$ we have
\[
                         e_J=\rho|J|+w(J)-1 .
\]
Hence the tree has density $\rho$ if the total weight is one.
In this case balance is equivalent to requiring nonnegative weight
on both sides of every interior edge. Indeed, each side then has
weight at most one. The complement of any connected nonempty $J$
is a disjoint union of such sides, so $w(J)\le1$. Add the resulting
bounds for $e_J$ over components. Necessity follows by applying
balance to the two sides. Every interior vertex of a balanced tree
has degree at least $\rho$, so no position in the completed tree is
a leaf.

Let $B$ be the reduced denominator of $\rho$.
We can attach a path of any weight in $[0,1)$ that is a multiple
of $1/B$. Starting at its free tip put $p_l=\{-l\rho\}$ for $l\ge0$,
where braces denote fractional part. Give position $l\ge1$ exactly
$\rho-1+p_l-p_{l-1}$ new roots. This is an integer in $\{r-1,r\}$.
The weight of the first $l$ positions is $p_l$, and
$p_1,\ldots,p_B$ run through the whole grid. In particular,
a path of $B$ positions has weight zero. We can attach as many of
these paths as we like to any bare position, preserving every old
cut weight. The nearest position on each path has a root neighbour.
This supplies the required paths of length two in Lemma~\ref{lem:host}.

\subsection{Meeting the finite upper estimate}

Choose $i,L$ minimizing the fraction in Theorem~\ref{thm:number}.
Put
\[
  j=\floor{(ri+1+L)/h},\qquad W=hj-ri-L\in(1-h,1].
\]
We build a core of $j$ positions and weight $W$, with $i$ bare
positions on a path. Each subtree directed away from the top
will have weight in $[0,1]$.

For $0\le t\le i$ let $j_t=\ceil{rt/h}$, so $j_i\le j$. Start
with the empty tree. At step $t=1,\ldots,i$ put a bare vertex
above the previous tree, joining it to the old top if there is one.
Give it $j_t-j_{t-1}-1$ further children, each carrying $r$ roots.
There is at least one such child since $r/h\ge2$. The new total
weight is $hj_t-rt\in[0,h)$, as required.

Add the remaining $j-j_i$ positions one by one above the top.
Give each $r$ roots if adding $h$ keeps the weight at most one,
and $r-1$ roots otherwise. At each of these steps the new weight
lies in $(0,1]$ and is the old weight plus $h$ modulo one. Thus
the final weight is $W$. If there were no further steps, this
also follows from $0<W=hj_i-ri-L\le hj_i-ri<h\le1$, forcing $L=0$.
Consequently the core has
\[
              e=\rho j+W-1=(r+1)j-1-ri-L
\]
edges. In particular $(e+i)/j=C_b$.

If $W<1$, join a path of weight $1-W$ to the top. To obtain
exactly $b$ bare positions attach $b-i$ branches of weight zero
to the top. Each starts with a bare position of weight $1-\rho$.
Give it $\floor{(\rho-1)/h}$ children of weight $h$ and fill
the remainder of $\rho-1$ by a path if necessary. Finally attach
$c$ paths of weight zero to each of the $i$ original bare positions.
All path weights requested lie on our grid. Every descendant weight
belongs to $[0,1]$, and the total is one. This proves balance.

Fix $1<s<C_b$. Choose $c,k_0$ from Lemma~\ref{lem:host}
for the original core, and use this $c$ in the completion.
For every fixed $k\ge k_0$ the completed power contains
$(F_c)_{R_c}^k$. Letting $s$ increase to $C_b$ gives the lower
bound. For $b=0$ take the path of $B$ positions and add one
more root at its last position. This raises its total weight
to one without changing any proper prefix weight. Now apply
Lemma~\ref{lem:host} with $z=0$ and $e/M=\rho$. This proves
Theorem~\ref{thm:number}.

The formula also gives the rate of approach to the unrestricted value.
For $b\ge1$,
\begin{equation}\label{eq:rate}
   \frac{h}{r(rb+1)}\le \rho+\frac hr-C_b\le\frac{h}{rb}.
\end{equation}
Indeed, subtract $(r-1)h/r$ from $n_L/j_L$. The difference is at
least $h(1+L)/(r(ri+1+L))$, giving the left inequality.
For $i=b$ and $L=0$ the difference is
$[1+(r-1)(rb+1-hj_0)]/(rj_0)\le 1/j_0\le h/(rb)$.
Letting $b$ tend to infinity and using~\eqref{eq:gap} proves
Theorem~\ref{thm:main}, subject only to the host lemma.

\section{A symmetric incidence relation}\label{sec:alpha}

We need two different effects from the same graph. Between sets of
vertices it should behave almost like a random graph. Yet a vertex
required to have a common neighbour with each of many fixed vertices
should have very few choices. We first build a finite graph of
\emph{letters}. The eventual vertices will carry long words of
independent letters.

Fix an integer $K\ge1$ and a real $0<\eps<1/4$. Choose
$m=2a+1$ large with $a$ even, and then a sufficiently large prime
$q$. For fixed $K,\eps$, all sufficiently large such $m$ and
then all sufficiently large primes $q$ give the projection estimate
and its corollary below, simultaneously for all the sets in their
statements. Write
\[
  E=\F_q^m,\qquad d=a+1,\qquad X=\bigwedge\nolimits^d E^*,
  \qquad p=q^{-m},\qquad R_0=\binom{m-1}{a}.
\]
Fix a nonzero volume form $\omega$ on $E$. Identify $x\in X$
with $\widehat x\in\bigwedge^a E$ by
$x(v_1,\ldots,v_d)=\omega(\widehat x\wedge v_1\wedge\cdots\wedge v_d)$.
Use two copies of the alphabet $\cA=X\times E^*$, with the uniform
measure $\mu$. Join $(x,A)$ to $(y,B)$ across the classes when
\begin{equation}\label{eq:letter}
       A+B=C(x,y),\qquad
       C(x,y)(u)=\omega(\widehat x\wedge\widehat y\wedge u).
\end{equation}
The relation is symmetric since $a$ is even. Its density at every
letter is $p$, since $x,A,y$ determine $B$.

For $0\ne u\in E$, the scalar form $C_u(x,y)=C(x,y)(u)$ has
rank $R_0$ and radical
\[
         Z_u=\{x\in X:\iota_u x=0\},
         \qquad (\iota_u x)(v_2,\ldots,v_d)=x(u,v_2,\ldots,v_d).
\]
Indeed, in a basis starting with $u$, components of $\widehat x$
containing $u$ disappear. On the remaining components the form
pairs complementary $a$-sets of the other $2a$ basis vectors,
with nonzero coefficients. The disappearing components correspond
exactly to $Z_u$.

\begin{lemma}\label{lem:mix}
For independent uniform letters $v,w$ and functions
$g,h:\cA\to[0,1]$,
\[
 \left|\E\,g(v)h(w)(\mathbf1_{v\sim w}-p)\right|
          \le p q^{-R_0/2}.
\]
\end{lemma}

\begin{proof}
Use the uniform $L^2$ norm. The operator $h\mapsto
\E_w\mathbf1_{v\sim w}h(w)$ sends the colour frequency zero to
$p\E h$. At any nonzero frequency $u\in E$, insert
$h(y,B)=h_0(y)\chi(B(u))$, where $\chi$ is a nontrivial additive
character of $\F_q$. The output is
\[
        p\,\chi(-A(u))\,\E_y\chi(C_u(x,y))h_0(y).
\]
The last transform times its adjoint has averaging kernel
$\mathbf1_{x-x'\in Z_u}$ by character orthogonality. Thus it is
$q^{-R_0}$ times projection onto the functions constant on cosets
of $Z_u$. Distinct input frequencies give orthogonal outputs.
Cauchy--Schwarz now gives the result.
\end{proof}

Call two letters \emph{compatible} if they have a common neighbour.
Suppose $(x,A)$ and $(y,B)$ are compatible. Subtracting their
equations with the same neighbour gives
\begin{equation}\label{eq:compat}
               x-y\in Z_u\quad\Longrightarrow\quad A(u)=B(u).
\end{equation}
We shall use the following estimate to obtain many independent
conditions of this kind.

\begin{lemma}[Projections]\label{lem:proj}
Let $F\subseteq X$ have density $\alpha\ge p^K$. For $y\in X$ put
\[
       H_y=\spn\{0\ne u\in E:(y+Z_u)\cap F\ne\varnothing\}.
\]
Then $\dim H_y\ge (1-\eps)m$ except for a proportion at most $p$
of the $y$.
\end{lemma}

\begin{corollary}\label{cor:cap}
If $\mathcal B\subseteq\cA$ has measure at least $p^K$, the letters
compatible with every member of $\mathcal B$ have measure at most
$2p^{1-\eps}$.
\end{corollary}

\begin{proof}
Take $F$ to be the projection of $\mathcal B$ onto $X$. Its density
is at least $\mu(\mathcal B)$. For a fixed $y$, choose a basis of
$H_y$ from its displayed generating set. For each basis vector $u$
choose a letter $(x,A)\in\mathcal B$ with $x-y\in Z_u$.
Equation~\eqref{eq:compat} prescribes $B(u)$ for every eligible
$(y,B)$. Their proportion over $y$ is at most $q^{-\dim H_y}$.
Averaging and using Lemma~\ref{lem:proj} gives $p+p^{1-\eps}$.
\end{proof}

\section{Mixing by subspace averages}\label{sec:mix}

Why use many subspace dimensions? A single random subspace may kill
a given exterior tensor simply by containing one of a few low-dimensional
witnesses. This gives too much weight to some Fourier frequencies.
The probability of containing a given witness is a polynomial in the
size of the random subspace. Interpolation cancels the terms of low
degree. We first count the witnesses that can survive this cancellation.

\subsection{Counting minimal witnesses}

Say that $J\le E$ \emph{kills} $\xi\in\bigwedge^d E$ if the image of
$\xi$ in $\bigwedge^d(E/J)$ vanishes. A witness is an inclusion-minimal
subspace killing $\xi$. Equivalently, view $\xi$ as an alternating
$d$-linear form on $E^*$. The annihilators of witnesses are exactly
the inclusion-maximal subspaces on which this form vanishes.

\begin{lemma}\label{lem:min}
In any finite dimension $m$, for $d\ge1$, the number of witnesses
of dimension $j$ is at most
\[
                  C_{d,j}q^{(d-1)j+\binom j2},
\]
where $C_{d,j}$ is independent of $q,m$ and $\xi$.
\end{lemma}

\begin{proof}
Use induction on $d+j$. For $\xi=0$ only the zero subspace is
minimal. For $\xi\ne0$ we have $j\ge1$, and for $d=1$ the line
spanned by $\xi$ is the only witness.

Suppose $d\ge2$ and $\xi\ne0$. Count pairs $(J,\varphi)$ consisting
of a witness of dimension $j$ and a functional $\varphi\in E^*$
vanishing on $J$ for which $\iota_\varphi\xi\ne0$. If every
functional vanishing on $J$ gave zero contraction, then
$\xi\in\bigwedge^d J$, by taking a basis extending one of $J$.
But modulo any hyperplane of $J$ this tensor would lie in the
$d$th exterior power of a line, which vanishes since $d\ge2$.
Thus linearity gives at least $(1-1/q)q^{m-j}$ choices per witness.

Fix $\varphi$ with nonzero contraction. Since $\varphi$ descends
to $E/J$, contraction commutes with this quotient and $J$ kills
$\iota_\varphi\xi$. Choose a witness $L\le J$ for that tensor,
of dimension $l$ between $1$ and $j$. Now $J/L$ is a witness
for the image of the original $\xi$ in $\bigwedge^d(E/L)$. Indeed
a smaller killing space inside $J/L$ would lift to a proper subspace
of $J$ killing $\xi$. Each choice of $L$ and $J/L$ determines $J$.

Apply induction first to $L$ and then to $J/L$. Multiplying by
$q^m$ choices of $\varphi$ and dividing by the lower bound per
witness gives, for a fixed $l$, an exponent of $q$ equal to
\begin{align*}
 &j+(d-2)l+\binom l2+(d-1)(j-l)+\binom{j-l}2\\
 &\hspace{25mm}=(d-1)j+\binom j2-(l-1)(j-l).
\end{align*}
Summing over $l$ and using $(1-1/q)^{-1}\le2$ proves the lemma.
\end{proof}

The exponent in Lemma~\ref{lem:min} is sharp for each $d\ge2$ and
$j\ge1$. Take a space with basis consisting of a basis of a
$(d-2)$-space $Y$ and $j$ pairs $f_i,g_i$. Write $\omega_Y$ for the
wedge of the basis of $Y$ (the scalar one if $d=2$), and put
\[
 \xi=\omega_Y\wedge\sum_{i=1}^j f_i\wedge g_i .
\]
For each symmetric $j\times j$ matrix $S$ and each $y_1,\ldots,y_j\in Y$
take the span $J$ of the vectors $v_i=f_i+\sum_k S_{ik}g_k+y_i$.
These $J$ are distinct, by projection onto the $f_i$ coordinates.
Replacing $f_i$ by $v_i$ leaves $\xi$ unchanged. Terms in $Y$
vanish, the diagonal terms vanish since $g_i\wedge g_i=0$, and
the off-diagonal terms cancel in pairs. Thus $J$ kills $\xi$. Modulo any hyperplane of $J$, write $v_i=c_i v$, with
$v$ spanning the surviving line. The image of $\xi$ is
$\omega_Y\wedge v\wedge\sum_i c_i g_i\ne0$, since the $c_i$ are not
all zero and $Y$, the $g_i$ and the surviving line are independent
in the quotient. This gives $q^{(d-2)j+j(j+1)/2}$ witnesses.

\subsection{What survives inversion}

Fix a nonzero $\xi\in\bigwedge^d E$. There are unique coefficients
$b(J)$ such that, for all $U\le E$,
\begin{equation}\label{eq:inv}
          \mathbf1_{U\text{ kills }\xi}=\sum_{J\le U} b(J).
\end{equation}
Indeed this determines $b(U)$ recursively. In particular $b(0)=0$.
If $b(J)\ne0$, then $J$ is a sum of witnesses. To see this, expand
by inclusion--exclusion the event that $U$ contains at least one
witness. Containing a list is equivalent to containing its sum.
Uniqueness in~\eqref{eq:inv} proves the assertion.

Fix $\kappa\ge1$. We claim, for $1\le j\le\kappa$, that
\begin{equation}\label{eq:mass}
          \sum_{\dim J=j}|b(J)|
             \le C_{d,\kappa}^* q^{dj+O(\kappa^3)}
\end{equation}
with absolute implied constant. A space of dimension at most
$\kappa$ has at most $q^{\kappa^2}$ subspaces, by listing up to
$\kappa$ generators and padding with zeros. The recursion gives
$|b(J)|\le(1+q^{\kappa^2})^j$.

Build $J$ by adding witnesses one at a time, each strictly
increasing the dimension. Given the current sum $S$ and next
witness $W$, first specify $D=S\cap W$ in at most $q^{\kappa^2}$
ways. If the increase is $\Delta$, then $W/D$ is a witness of
dimension $\Delta$ for the image of $\xi$ modulo $D$.
Lemma~\ref{lem:min} bounds its choices by
$C_{d,\Delta}q^{(d-1)\Delta+\binom\Delta2}$. The subspace $W/D$
determines $W$ by inverse image. The increases sum to $j$, and
there are at most $\kappa$ steps. Summing over compositions of $j$
and including the coefficient bound proves~\eqref{eq:mass}.

\subsection{Interpolation}

For a subspace $U\le E$ let $Z_U=\bigwedge^d(E/U)^*\subseteq X$,
the intersection of the $Z_u$ over nonzero $u\in U$. For a uniform
$k$-dimensional $U$ define
\[
             T_k g(y)=\E_U\E_{z\in Z_U}g(y+z).
\]
Fix a nontrivial additive character $\chi$ of $\F_q$.
Under the natural identification $X\cong(\bigwedge^d E)^*$, the
characters of $X$ are $y\mapsto\chi(y(\xi))$, indexed by
$\xi\in\bigwedge^d E$. Averaging over $Z_U$ fixes this character
if $U$ kills $\xi$, and gives zero otherwise. Thus the eigenvalue
of $T_k$ at $\xi\ne0$ is
\[
          \sum_J b(J)\pr[J\le U].
\]
For $j=\dim J$ we have
\begin{equation}\label{eq:poly}
 \pr[J\le U]=
       \prod_{i=0}^{j-1}\frac{q^k-q^i}{q^m-q^i}.
\end{equation}
This follows by counting ordered independent $j$-tuples. It gives
zero for $j>k$ and at most $2^j q^{-j(m-k)}$ otherwise.

Choose positive integers $t,\ell$ with $t\eps>K+2$ and
$\ell>3(K+3)$, and put $\kappa=t+\ell-1$. These choices precede
$m$ and $q$. For $m>\kappa$ form the signed operator
\[
     T=\sum_{k=t}^{\kappa} w_k T_k,\qquad
     w_k=\prod_{\substack{t\le i\le\kappa\\i\ne k}}
                    \frac{1-q^i}{q^k-q^i}.
\]
The weights sum to one and $\sum_k|w_k|\le\ell 2^{\ell-1}$,
since each factor has modulus at most two. They evaluate polynomials
of degree less than $\ell$ at $1$ from their values at the nodes
$q^k$. Thus~\eqref{eq:poly} contributes zero for $1\le j<\ell$,
since the first factor vanishes at $1$. For the remaining dimensions
$\ell\le j\le\kappa$, multiply the coefficient mass in~\eqref{eq:mass}
by the bound in~\eqref{eq:poly} and sum with weights $|w_k|$.
Every nonconstant eigenvalue of $T$ has modulus at most
\begin{align*}
  \sum_{k=t}^{\kappa}|w_k|\sum_{j=\ell}^{\kappa}
       C^*_{d,\kappa}q^{dj+O(\kappa^3)} 2^j q^{-j(m-k)}
    &\le C_{d,\kappa}' q^{-\ell(m-d)+O(\kappa^3)}\\
    &\le p^{K+2}.
\end{align*}
Indeed $m-d=(m-1)/2$. We first take $m$ sufficiently large so that
the exponent is strictly less than $-m(K+2)$, then take $q$ large
enough to absorb the constant.

\begin{proof}[Proof of Lemma~\ref{lem:proj}]
If $\dim H_y<(1-\eps)m$, a hit of $F$ in $y+Z_U$ requires
$U\le H_y$. Counting ordered independent $k$-tuples again gives
\[
        T_k\mathbf1_F(y)\le\pr[U\le H_y]\le 2^k q^{-k\eps m}
                     \qquad(t\le k\le\kappa).
\]

Thus on this exceptional set, for sufficiently large $q$,
\[
  |T\mathbf1_F(y)|\le\sum_k |w_k|2^k q^{-k\eps m}
     \le \ell 2^{\ell-1+\kappa}p^{t\eps}\le\alpha/2,
\]
since $t\eps>K+2$ and $\alpha\ge p^K$.
On the other hand $T$ fixes constants, so character orthogonality
gives
\[
       \|T\mathbf1_F-\alpha\|_2^2
           \le p^{2K+4}\|\mathbf1_F-\alpha\|_2^2
           \le p^{2K+4}\alpha .
\]
The exceptional proportion is at most $4p^{2K+4}/\alpha\le p$.
\end{proof}

\section{From letters to words}\label{sec:word}

We now prove Lemma~\ref{lem:host}. We use the random words
and shared lists of~\cite[Sections~4--5]{Q}. The symmetric
incidence relation lets us impose the list restrictions on
both sides at once. Fix the core and the slope $s$.
By increasing $s$ slightly if necessary we may take it rational.
Write $r_0\ge1$ for the largest number of private roots at a single
position. Choose $0<\eps<1/4$ and a positive integer $K$ so that
\begin{equation}\label{eq:budget}
    e+z-sM-3M\eps-\frac{s(P+z)}K>4\eps .
\end{equation}
Use the alphabet above with these $K,\eps$. The requirements below
on $m$ involve only the fixed data, $K$ and $\eps$. We may make
$R_0/m$ arbitrarily large before choosing $q$.

\subsection{Counting one copy in one coordinate}

For $S\subseteq\cA$ put $\overline\mu(S)=\max(\mu(S),p^{r_0+2})$.
Suppose the letter at position $v$ is required to lie in $S_v$.
For independent uniform letters the probability of obeying these
restrictions and all $M-1$ edges between positions is at most
\begin{equation}\label{eq:tel}
                2p^{M-1}\prod_v\overline\mu(S_v).
\end{equation}

Indeed replace the edge indicators by $p$ one at a time.
In each difference fix all variables except the two endpoints
of the changed edge. The remaining factors split into a function
of each endpoint and a constant, all in $[0,1]$, since no edge is
repeated. Lemma~\ref{lem:mix} bounds the total error from all
replacements by $(M-1)pq^{-R_0/2}$. For large $m$ this is at most
$p^{M-1+(r_0+2)M}$, which proves~\eqref{eq:tel}.

\subsection{Root lists}

Take two classes of $N=p^{-sL}$ vertices, with $L$ tending to
infinity through multiples of the denominator of $s$. Give each
vertex a word of $L$ independent uniform letters, independently
between vertices. A cross pair is an edge if~\eqref{eq:letter}
holds in every coordinate. Its probability is $p^L$.

Consider an ordered list of $b$ distinct vertices in one class,
$1\le b\le r_0$. In coordinate $i$ let $S_i$ consist of the letters
adjacent to all their letters. Call the list good if
\begin{equation}\label{eq:good}
                  \prod_{i=1}^L\overline\mu(S_i)
                            \le p^{(b-\eps)L}.
\end{equation}
We claim that the probability of any bad list is $o(p^L)$.

In one coordinate the unknown letter $(x,A)$ satisfies $b$ equations
$A-C(x,y_j)=-B_j$ in $E^*$. If the $mb$ scalar equations have full
rank, the measure of solutions is exactly $p^b$. Otherwise there is
a nonzero tuple $(u_1,\ldots,u_b)\in E^b$ with
$\sum_j C_{u_j}(\,\cdot\,,y_j)=0$. For each such tuple fix all
$y_j$ except one with $u_j\ne0$. The remaining linear map has
rank $R_0$, so this has probability at most $q^{-R_0}$.

Thus the probability of rank deficiency is at most $q^{mr_0-R_0}$.
A bad list requires more than $\eps L/r_0$ deficient coordinates.
By independence and a union bound over the choices of lists and
coordinates, the probability of any bad list is at most
\[
        2r_0 N^{r_0} 2^L (q^{mr_0-R_0})^{\eps L/r_0}=o(p^L),
\]
by taking $m$ sufficiently large.

\subsection{Roots at distance two}

Now take an integer $c\ge|\cA|$ and set $k=k_0=Kc$. The roots attached at distance
two from one bare position form a list of $c$ vertices in the
same class as that position. In a single coordinate let $\mathcal B$
be the set of letters appearing on this list, and $S$ the set of
letters compatible with all of $\mathcal B$. Any copy requires
the letter at the bare position to be in $S$, regardless of the
intermediate vertices on the paths.

When $\mu(\mathcal B)\ge p^K$, Corollary~\ref{cor:cap} gives
$\overline\mu(S)\le 2p^{1-\eps}$. Otherwise all $c$ independent
samples have fallen in some subset of measure less than $p^K$.
There are at most $2^{|\cA|}$ choices for this subset. Thus
\begin{equation}\label{eq:bare}
       \E\bigl[\overline\mu(S)^k\bigr]
       \le (2p^{1-\eps})^k+2^{|\cA|}p^{Kc}
       \le p^{(1-2\eps)k}.
\end{equation}
The last inequality holds for large $q$ since $|\cA|\le c\le k$
and $p^{-\eps}\ge4$. This moment is where the power $k$ enters.
All $k$ copies must comply with the \emph{same} list.

\subsection{Counting all placements}

The power is connected and bipartite, with at most two choices of
orientation. Fix an injective placement of the $P+cz$ shared roots
and $kM$ positions respecting one orientation. We leave out all
intermediate vertices of the added paths.

We seek an upper bound on the probability of an occurrence
\emph{and} goodness of all lists in~\eqref{eq:good}. Before
exposing any words, enlarge this event by retaining only the
goodness tests for the marked positions of this placement.
These tests depend solely on the $P$ original root words.
We never condition on global goodness.

Now expose the shared root words. At each marked position take
the set from its list of adjacent roots, and at each bare position
take the compatible set from its list at distance two. Apply
\eqref{eq:tel} independently in all $k$ copies and $L$ coordinates.
On averaging over the root words, use~\eqref{eq:good} for the
retained lists. The other $cz$ root words are independent of
these tests and of one another, so~\eqref{eq:bare} applies
separately at each bare position in each coordinate. Thus the
sum over placements is at most
\[
 \begin{split}
   &2N^{P+cz+kM}2^{kL}
       p^{[M-1+P-(M-z)\eps+(1-2\eps)z]kL}\\
   &\hspace{13mm}\le 2N^{P+cz+kM}2^{kL}p^{(e+z-3M\eps)kL}.
 \end{split}
\]
Since $(P+cz)/k\le(P+z)/K$, inequality~\eqref{eq:budget} and
$2\le p^{-\eps}$ make this at most $2p^{3\eps kL}$. Take $c$
large enough that $3\eps k>1$. Including the probability of a bad
list, the probability of any occurrence is $o(p^L)$.

The expected number of edges is $N^2p^L$. Discarding hosts with
an occurrence costs at most $N^2 o(p^L)$ in expectation. Some
admissible host therefore has at least $N^{f(s)}/2$ edges. The
orders $2N$ grow in a fixed geometric progression, so adding
isolated vertices gives the desired lower bound for all sufficiently
large orders. The same hosts exclude every higher power.
This proves Lemma~\ref{lem:host} and completes the proofs of
Theorems~\ref{thm:main} and~\ref{thm:number}.

\section{Strict balance}\label{sec:strict}

For a tree rooted at its leaves, strict balance requires both sides
of every interior edge to have positive weight. The argument in
Section~\ref{sec:reduction} proves sufficiency as well, since the
complement of a proper connected set contains at least one side.
We shall use paths of positive weight less than one. They can always
be chosen shorter than the reduced denominator, so that every nonempty
prefix has positive weight less than one.

\subsection{Between consecutive integers}

Fix $r<x<r+1$ with $r\ge2$ an integer, and let
$\beta<f(x+(r+1-x)/r)$. Choose a rational $\rho$ with $r<\rho<x$
so near $x$ that $E(\rho)>\beta$. By Theorem~\ref{thm:main} we
can fix a balanced tree rooted at its leaves, with $M$ interior
vertices, and a power $k$ giving a lower bound of exponent
$\gamma>\beta$. We will keep this entire tree as we vary the density.

Let $\sigma$ be rational, distinct from $x$ and sufficiently close
to it, with reduced denominator $B'$. Then
\[
       \frac{M+1}{B'}<\sigma-\rho<1-\frac{M+1}{B'}.
\]
Indeed $\sigma-\rho$ stays bounded away from zero and one, while
$B'$ tends to infinity. Only finitely many rationals of bounded
denominator lie in a bounded interval.

Here is the extension argument of~\cite[Lemma~14]{Q}. Split one
unit from each interior edge between its two ends, paying each
end the weight of the opposite side at density $\rho$. A root
edge pays its full unit to its interior end. Each vertex with $a$
roots receives $a+1-(1+a-\rho)=\rho$. Round the interior splits
to positive multiples of $1/B'$ summing to one, changing each
share by at most $1/B'$. The error at any vertex is at most
$(M-1)/B'$, so each vertex now lacks a multiple of $1/B'$ strictly
between zero and one to reach $\sigma$. Attach a path of this
weight, using $\sigma$ in the path construction. On the edge
towards the old tree, the $l$th vertex from the tip sends
$\{-l\sigma\}$ to the next vertex and keeps the rest. Thus the
old vertex receives the deficit and each new position receives
$\sigma$. All interior shares are positive. Summing gives the
density $\sigma$, and every nonempty proper interior set has
a boundary edge paying something outside it. This gives strict
balance.

Every old root is still a root and every old position still a
position. Hence the new power contains the old one. Even the
exponent $\gamma$ and the power threshold $k$ work throughout
this punctured neighbourhood. The upper bound follows from
$E_{\rm str}\le E$ and Theorem~\ref{thm:main}, proving both
limits at $x$. The argument does not assert equality of the
two suprema at a rational $x$ itself.

\subsection{At an integer}

Fix an integer $r\ge2$. At every rational $\rho\ge2$ the path
for $b=0$ in Section~\ref{sec:reduction} is strictly balanced,
since every proper nonempty prefix has weight strictly between
zero and one. Thus $E_{\rm str}(\rho)\ge f(\rho)$. At $\rho=r$
strict balance with more than one interior vertex would allow
at most $r-1$ root neighbours per vertex and hence fewer than
$r|I|$ edges. Only the star remains, so $E_{\rm str}(r)=f(r)$.

For $r-1<\rho<r$ the same bound of $r-1$ root neighbours holds
even without strict balance. Since $r\ge2$, adding one root
at each bare vertex preserves this bound. Hence~\eqref{eq:pad}
gives $E(\rho)\le f(r)$. To approach this bound, take a fixed path
of $m\ge2$ positions with $r-1$ private roots each. Its ratio
$e/m$ is $r-1/m$. For rational $\rho=r-\theta$ with
$0<\theta<1/m$, the first $m$ prefix weights of the path construction
at $\rho$ are $\theta,2\theta,\ldots,m\theta$. Thus the fixed
path occurs at the start of the strictly balanced path completed
at the reduced denominator $B$ of $\rho$. Indeed $B>m$ since
$0<\theta<1/m$, so the extra root at the last position leaves
our fragment unchanged. This works also for $r=2$.
In that case the path rule permits zero roots at some later
positions, but both end positions have roots and no interior
position is a leaf. Lemma~\ref{lem:host} with $z=0$ now gives the
left limit $f(r)$ by letting $m$ tend to infinity.

For the right limit~\cite[Theorem~5]{Q}, the symmetric host gives
a short construction. Take a path of $u$ bare vertices and give
each $r-1$ additional neighbours, each carrying $r$ private roots.
This core has $M=ru$ positions, $e=rM-1$ edges and
\[
                   \frac{e+u}{M}=r+\frac{u-1}{ru}.
\]
Fix $1<s<r+1/r$. Take $u$ large enough for this ratio to exceed
$s$, then choose $c,k_0$ by Lemma~\ref{lem:host}. At rational
density $\rho=r+\theta$ with $\theta>0$ small, give each bare
vertex $c$ paths of weight $(r+1)\theta$. Together with its $r-1$
other neighbours it now contributes
\[
       w=1-\rho+(r-1)(1-\theta)+c(r+1)\theta
         =(c(r+1)-r)\theta>0 .
\]
Choose $\theta$ small enough that $uw<1$ and $(r+1)\theta<1$.
Finish at one end of the bare path with a path of weight $1-uw$.
All these weights are on the required grid. The first position
of each attached path has at least $r-1$ roots, as required in
Lemma~\ref{lem:host}. Across the bare path
the successive branch weights are $w,2w,\ldots,(u-1)w$, and every
other cut also has both weights positive. This proves strict
balance and gives the lower bound of exponent $f(s)$ uniformly
from the right. The upper bound in Theorem~\ref{thm:main} gives
the matching limit. This completes Theorem~\ref{thm:limits}.

\begin{proof}[Proof of Corollary~\ref{cor:few}]
Since $E(\rho)<2$ and $E_{\rm str}(\rho)\ge f(\rho)$, the
difference is less than $1/\rho$. Hence the exceptional densities
are bounded. An infinite set of them would have an accumulation
point $x\ge2$ and a subsequence tending to it from one side.
Theorem~\ref{thm:limits} makes the differences tend to zero
along this subsequence.
\end{proof}

Two questions remain. What is $E(\rho)$ for $1<\rho<2$?
For a nonintegral rational $\rho>2$, must strict balance give
the same supremum as balance?

\clearpage
\section{Formal verification}

The formal proofs use Lean 4.34.1 and Mathlib. The supplement is at
\begin{center}
\url{https://github.com/king-tero/sharp-tree-power-exponents}.
\end{center}
The file \texttt{lean/SharpPowers.lean} imports the proofs below,
including the inputs from~\cite{N} and~\cite{Q}. Unqualified names belong to
the namespace \texttt{Envelope}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations\\
\midrule
Theorem~\ref{thm:main} & \verb|full|, \verb|nonattainment|, \verb|two|\\
Theorem~\ref{thm:number} and~\eqref{eq:rate}
 & \verb|profile_window|, \verb|window_bounds|\\
Integer case & \verb|integer_profile|, \verb|one_exception_two|\\
One bare vertex & \verb|one_bare_failure|\\
Theorem~\ref{thm:limits}, nonintegers & \verb|strict_uniform|, \verb|common_limit|\\
Strict lower bound & \verb|strict_base|\\
Strict value at an integer & \verb|Endpoint.strict_integer_value|\\
Theorem~\ref{thm:limits}, integers & \verb|FromLeft.left_limit|, \verb|Endpoint.right_limit|\\
Corollary~\ref{cor:few} & \verb|finite_defects|\\
\bottomrule
\end{tabular}
\end{center}

The host lemma, \verb|Filters.Pattern.fragment_lower|, applies
inside any tree containing the prescribed configuration. In
characteristic two the formal proof pairs blocks of alternating
forms for symmetry and repeats the pairing to increase rank.
For mixing and projection it proves sufficient variants of the
estimates in Sections~\ref{sec:alpha} and~\ref{sec:mix}, using
real sums over annihilators. The declaration
\verb|Exteriors.firstKill_card_bound| proves Lemma~\ref{lem:min}
for alternating maps. Its sharpness example is handwritten.

Lean uses the construction of~\cite{Q} for both limits at an
integer. On the left it applies \verb|Density.fragment_lower| to a
double star in place of the path in Section~\ref{sec:strict}.
On the right it uses two oppositely oriented copies of the earlier
one-sided pattern.

\paragraph{Acknowledgement.}
AI assisted with the research, literature searches, formal
verification and exposition.

\end{document}